\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=156mm,height=238mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 95 — Five Digits Give Unique Addresses, Six Give Stable Overlaps in a Three-Dimensional Affine Family},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\re}{\operatorname{Re}}\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\numberwithin{equation}{section}
\newcommand{\HH}{\mathcal H}

\newcommand{\G}{G_*}
\newcommand{\T}{T_*}
\newcommand{\dH}{\dim_{\mathrm H}}
\newcommand{\vx}{\mathbf v}

\title[CGI 95 --- Unique addresses and stable overlaps]{CGI 95 --- Five Digits Give Unique Addresses,\\
Six Give Stable Overlaps\\ in a Three-Dimensional Affine Family}
\author{Rui Hao}\date{2 January 2027}
\dedicatory{\upshape This is the ninety-fifth paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
We study an explicit family of affine series in three real dimensions.
The common linear part at each level and the individual digit translations
may vary within specified bounds. Five digits give unique addresses.
With six digits the image is connected and has Hausdorff dimension
between $2.70649$ and $2.792$. Adjacent first cylinders intersect in
dimension greater than $0.2132$ under every relative translation of
norm at most $10^{-5}$. Every nonempty relatively open subset of the
image contains a set of dimension greater than $0.2132$ whose points have
multiple addresses. For almost every address under the uniform product
measure, the upper density of possible first differences with other
addresses of the same point is below $0.004808$. We count distinct
blocks that pass a necessary difference test and control longer
continuations by a sequence of planar projections.
\end{abstract}
\maketitle

\section{The family}

Consider the power series $F_\omega(s)=\sum_{j\ge0}\omega_j s^j$
with digits in $\{0,1,2,3,4,5\}$. Evaluate it at one real and one
nonreal argument,
\[
 r=-1/2.7182818285,\qquad
 \zeta=(-0.7821638160+1.4513792039\,i)^{-1}.
\]
The two evaluations give the three real coordinates of
$\pi_*(\omega)=(F_\omega(r),F_\omega(\zeta))$.
With digits $0$ through $4$ they determine the entire sequence.
Allowing $5$ gives infinite tails $u,v$ such that
\begin{equation}\label{twopoints}
 \begin{split}
 \pi_*(13210u)&=\pi_*(00005v),\\
 \pi_*(13220u)&=\pi_*(00015v).
 \end{split}
\end{equation}
Juxtaposition denotes concatenation. These equalities use the full
tails. Increasing the fourth digit on both sides by one moves the
common point by $(r^3,\zeta^3)\ne0$. We prove existence of the
tails in Section~\ref{sec:cover}. The transition from separation to
overlap persists when the coefficients vary with the level.

\subsection*{The perturbed series}

Write $\R^3=\R\times\C$ with the Euclidean norm. Put
\[
 \G(x,z)=(-E x,(-P+iQ)z),\qquad \vx=(1,1),\qquad
 \T=\G^{-1},
\]
where $E,P,Q$ have the exact values
\[
  E=2.7182818285,\qquad P=0.7821638160,\qquad Q=1.4513792039 .
\]
At each level $j\ge0$ choose a real matrix $G_j$ and six
translations $c_{j,d}$, $0\le d\le5$, with entrywise bounds
\begin{equation}\label{box}
 |G_j-\G|_{\max}\le1.01\cdot10^{-10},\qquad
 |c_{j,d}-d\vx|_{\max}\le10^{-26}.
\end{equation}
Let $T_j=G_j^{-1}$, $A_0=I$ and $A_j=T_0\cdots T_{j-1}$. Consider
\[
 \pi(\omega)=\sum_{j\ge0} A_jc_{j,\omega_j},\qquad
 K_m=\pi(\{0,\ldots,m-1\}^{\mathbb N_0}),\quad 2\le m\le6.
\]
A cylinder is the image of the addresses with a specified prefix.
Write $C_d$ for the first cylinder of $K_6$ with digit $d$.
All conclusions apply also to systems started at any later level.

\begin{theorem}\label{main}
The sets $K_m$ for $m\le5$ have disjoint first cylinders and unique
addresses. The set $K_6$ is connected, with
\[
  2.70649<\dH K_6<2.792 .
\]
Only adjacent first cylinders can meet. For $1\le d\le5$ and
$\|t\|\le10^{-5}$,
\begin{equation}\label{cross}
 \dH\big(C_d\cap(C_{d-1}+t)\big)
 \ \ge\ \frac{2\log2}{13\log1.649}>0.2132 .
\end{equation}
If all $G_j$ are equal, the bound in \eqref{cross} still holds after
deleting the zero sets of countably many nonzero real analytic
functions on $\R^3$. In particular it holds for points whose three
real coordinates are algebraically independent over $\overline{\mathbb Q}$.
\end{theorem}

\begin{theorem}\label{fiber}
In every fiber of $\pi$ there are at most $11$ possible initial
words of length $16$. The number of length $n$ prefixes in a
fiber is at most $11^{\lceil n/16\rceil}$. For independent uniform
digits, almost every address $\omega$ satisfies
\[
 \limsup_{n\to\infty}\frac1n\#\{0\le k<n:
 \exists\eta\ne\omega,\ \pi(\eta)=\pi(\omega),\
 \min\{j:\eta_j\ne\omega_j\}=k\}<0.004808 .
\]
\end{theorem}

\begin{corollary}\label{local}
Every nonempty relatively open subset of $K_6$ contains a set of
Hausdorff dimension at least
$2\log 2/(13\log 1.649)>0.2132$ consisting entirely of points with at least two addresses.
\end{corollary}
\begin{proof}
Fix a point in the open set and one of its addresses. Cylinder
diameters tend uniformly to zero by the contraction bound in Section~2.
A sufficiently long prefix therefore has its whole cylinder in the
open set. Apply \eqref{cross} with $t=0$ to two adjacent first cylinders
of the system starting after this prefix. Prepending the prefix is
an invertible affine map of the tail image onto the cylinder, with
linear part $A_n$ for a prefix of length $n$. This map preserves
Hausdorff dimension and the two addresses remain distinct.
\end{proof}

The corollary concerns the location of common values. The density
in Theorem~\ref{fiber} concerns positions along a single address.

\subsection*{Related work}
For the central system $c_{j,d}=d\vx$, $G_j=\G$, equality of two
outputs amounts to a common real and nonreal zero of a series
with digit differences as coefficients. Shmerkin and Solomyak
\cite{SS} relate such zeros to connectedness for pairs of affine
maps. Hare and Sidorov \cite{HS} study topology, simultaneous
expansions and uniqueness. Covering methods for stable intersections
of higher dimensional Cantor sets are developed by Nassiri and
Zareh Bidaki \cite{NZ}. Here a common matrix at each level lets us
track differences in three coordinates. Small independent translation
errors disrupt the equality of different realizations of the same
digit difference. We postpone these errors for a fixed time.
This gives both separation of the resulting common points and two
distinct limiting directions in the stationary linear case.
We give the finite verification rules in the proofs.

In the Complex Geometry of Integers series, CGI~81 \cite{H81}
studies Euclidean embeddings of infinite branching spaces.
CGI~86 \cite{H86} separates compatible root sequences with
two holomorphic coordinates, and CGI~90 \cite{H90} studies
observations that distinguish sheets of finite covers on root towers.
Here the observation map is prescribed. In the central case its
coordinates are evaluations of the same digit series on the real
axis and in the complex plane. The five-to-six transition concerns
this affine family. It gives no universal digit threshold for root
towers or for the spacing of finite words.

\section{Normalized differences and projection}

The numerical bounds used below follow from the two blocks of $\G$
and $\|G_j-\G\|\le3.03\cdot10^{-10}$. In particular
\[
 \|G_j\|<2.72,\quad \|T_j\|<0.607,\quad
 \|T_j-\T\|<2\cdot10^{-10},\quad |\det T_j|<0.13534 .
\]
The determinant bound follows by decreasing each singular value
of $\G$ by $3.03\cdot10^{-10}$ before taking reciprocals.
The tail $X_j(\omega)$ starts at level $j$ in its own coordinates,
so $X_j=c_{j,\omega_j}+T_jX_{j+1}$.
For two addresses put $d_j=\omega_j-\eta_j$ and
$\epsilon_j=c_{j,\omega_j}-c_{j,\eta_j}-d_j\vx$.
The residuals for prescribed difference $t$ are
\begin{equation}\label{states}
 R_0=d_0\vx+\epsilon_0-t,\qquad
 R_j=G_{j-1}R_{j-1}+d_j\vx+\epsilon_j .
\end{equation}
Their boundedness is equivalent to $\pi(\omega)-\pi(\eta)=t$.
Indeed, $A_jR_j$ is the partial difference through $j$ minus $t$.
For exact equality $R_j$ is the negative remaining tail expressed
at level $j$, of norm less than $11$.

\subsection*{Moving quotients}
Define $l_0=0\in\R^2$ and let $(1,l_{j+1})$ be proportional to
$G_j(1,l_j)$. Write $H_j(x,z)=z-l_jx$. With the block entries
$G_j=\left(\begin{smallmatrix}a_j&u_j\\ w_j&D_j\end{smallmatrix}\right)$
we have
\begin{equation}\label{proj}
  H_{j+1}G_j=B_jH_j,\qquad B_j=D_j-l_{j+1}u_j.
\end{equation}
Indeed $l_{j+1}=(w_j+D_jl_j)/(a_j+u_jl_j)$. The ball
$\|l_j\|\le10^{-8}$ is invariant by this formula since
$\|w_j\|,\|u_j\|<2\cdot10^{-10}$, $\|D_j\|<1.649$ and
$|a_j|>2.718$. Consequently $B_j$ is within $4\cdot10^{-10}$
of multiplication by $-P+iQ$, and $\|B_j\|<1.649$.

\section{A necessary test for branching prefixes}\label{sec:filter}

We first derive a test on digit differences that is independent of
the matrix sequence. Fix $b=4$ or $5$. Suppose two outputs at a
fresh start are within $10^{-16}$ and their first digits differ,
with $d_0>0$ after exchanging the two. Assume $|d_j|\le b$ for all
$j$. We use the test for $m\le17$ digits.
Let $S=10^{22}$, and compute $V_i$ by applying $\T$ successively to
$\vx$ for $1\le i\le60$, rounding after each step to the grid
$S^{-1}\mathbb Z^3$, with error at most one grid unit per coordinate.
Use the three coordinate normals and
$V_i\times V_j$ for $1\le i<j\le10$. For each proposed
prefix, compute $r$ by starting at zero and applying
$r\mapsto\G r+d\vx$ successively with the same precision.
Keep it only if for every normal $h$
\begin{equation}\label{cut}
 |h\cdot r|\le b\sum_{i=1}^{60}|h\cdot V_i|
  +\left(10^{-6}+3\cdot10^{-9}(2.72)^m\right)\|h\|_1 .
\end{equation}

To see necessity take $t$ equal to the true difference in
\eqref{states}. At each step the error from using the central
matrix on a true state is at most $11(3.03\cdot10^{-10})$.
The omitted initial $t$, translation errors, and grid errors,
together with the geometric sum of the matrix errors, give
$\|r-R_{m-1}\|\le3\cdot10^{-9}(2.72)^m$. For the remaining
tail, the difference of an $i$-fold product from $\T^i$ has
norm at most $2\cdot10^{-10}i(0.607)^{i-1}$. Thus the tail
replacement error is bounded by
\[
 5\sqrt2\left(\frac{2\cdot10^{-10}}{(1-0.607)^2}
        +\frac{0.607^{61}}{1-0.607}\right)+10^{-16}<10^{-6},
\]
where $10^{-16}$ covers grid and translation errors. This proves
\eqref{cut} by taking scalar products.

\subsection*{Finite counts}
Extend every survivor by all integers from $-b$ through $b$.
The successive counts for $b=4$ are $1,1,1,0$. For $b=5$ they are
\[
  1,2,3,3,4,8,12,20,35,49,73,108,167,253,374,574,957 .
\]
The only positive surviving initial difference is $1$.
For the set $W$ of $957$ final words the integer sum is
\begin{equation}\label{bad}
  2\sum_{w\in W}\prod_{i=0}^{16}(6-|w_i|)
   =389125102560 < 0.023\cdot6^{17}.
\end{equation}
All operations in this test can be performed on integers after
clearing denominators. Our convention takes the floor in each
coordinate, except that for the first forward coordinate we subtract
the floor of the positive-coefficient product $E x$ from the digit.

These counts prove separation for five digits and exclude
nonadjacent intersections for six. For later use, the five-digit
prefixes of the words in $W$ are exactly
\begin{equation}\label{fiveprefix}
 (1,3,2,1,-5),\quad (1,3,3,4,-3),\quad
 (1,4,5,3,-5),\quad (1,4,5,3,-4).
\end{equation}
In particular the constant addresses with digits $0$ and $5$ each
give a uniquely addressed point, since every possible first split
requires both signs among the first five differences.

\subsection*{Counting distinct first blocks}
Write $\mathcal A=\{0,\ldots,5\}$ and $U_0=W\cup(-W)$. Call
$a\in\mathcal A^{17}$ bad if there is a $w\in U_0$ with
$a-w\in\mathcal A^{17}$, using coordinatewise subtraction.
Formula \eqref{bad} counts ordered pairs, so one bad block can
contribute several times. We count the set $\mathcal B$ of bad
blocks directly. Define
\[
 V_{j,d}=\{w\in U_0:0\le d-w_j\le5\},\qquad
 N(17,U)=\mathbf{1}_{\{U\ne\varnothing\}},
\]
and for $j=16,\ldots,0$ set
\[
 N(j,U)=\sum_{d=0}^5 N(j+1,U\cap V_{j,d}).
\]
Here $U$ consists of differences compatible with the first $j$ digits.
The six branches have disjoint first-block choices at position $j$.
At depth $17$ we count one block whenever at least one compatible
difference remains. Induction therefore counts each first block once.
The recursion on the $1914$ initial differences gives
\begin{equation}\label{distinct}
 |\mathcal B|=N(0,U_0)=81\,369\,094\,680,\qquad
 p=\frac{|\mathcal B|}{6^{17}}<q:=0.004808 .
\end{equation}

A second count uses \eqref{fiveprefix}. For $w\in W$ the first digit
of $a$ has five possibilities, and the second must be at least $3$.
For $w\in-W$ the second digit is at most $2$. Complementing each digit
by $d\mapsto5-d$ exchanges these disjoint cases.
For each second digit $3,4,5$ in the positive case, delete the first
two entries from every compatible difference, merge identical suffixes,
and repeat the recursion on the remaining digits. The three counts
are respectively
\[
 2\,431\,436\,520,\qquad 2\,852\,736\,474,\qquad 2\,852\,736\,474.
\]
Their sum times $2\cdot5$ agrees with \eqref{distinct}.

Along an independent uniform address the length $17$ blocks at starts
in each fixed residue class modulo $17$ are independent and uniform.
The strong law in all seventeen classes gives limiting frequency $p$
for bad starts. If two addresses for the same point first differ at
position $k$, cancel their common prefix using invertibility of $A_k$.
The test on the tail forces the block starting at $k$ to be bad.
Thus the upper density of possible first differences is at most $p$
almost surely. Passing the finite test alone does not certify an
infinite continuation. This proves the frequency assertion of
Theorem~\ref{fiber}.

\subsection*{The number of prefixes in one fiber}
For the uniform fiber assertion form
\[
 D=\{0^{16-j}w_0\cdots w_{j-1}:w\in W,\ 1\le j\le16\}.
\]
In lexicographic order join $x<y$ in $D$ if $y-x\in D$,
using coordinatewise subtraction. There are $1397$ vertices
and the largest clique has size $10$. For an explicit recursion,
the clique number of a nonempty induced set $U$ is the larger of
the number on $U\setminus\{x\}$ and one plus the number on
$U\cap N(x)$, where $x=\min U$ and the empty value is zero.
Subtract the least prefix in the fiber from all others.
The resulting words form a clique by applying \eqref{cut} at
the first difference of each pair. This gives $11$ choices.
Conditioning on any prefix gives a single tail value, so the
bound iterates and proves Theorem~\ref{fiber}.

\section{Dimension of the full image}

Set $\rho=2.72$. We count the initial $2n$ digits of addresses
falling in a set of diameter $10^{-16}\rho^{-n}$. For almost
every address the fraction of bad starts among the first $n$ positions
tends to $p<q$. Hence the sets on which the number is at most $qn$
for every $n\ge n_0$ increase to a set of full measure as $n_0$ grows.
Fix one such set $F$ of positive measure and its common $n_0$.
A test block can extend beyond position $n-1$.

Restrict to $F$ and to the given target set. In the prefix tree
down to level $n$ each branching node has two children and every
path through it has a bad start there. Indeed undoing a common
prefix of length $k\le n$ gives diameter at most $10^{-16}$
by $\|A_k^{-1}\|\le\rho^k$. Dividing mass equally at every
split gives each leaf mass at least $2^{-qn}$. Thus at most
$2^{qn}$ prefixes occur.

\subsection*{Continuation in the moving quotient}
Center the tails $X_j$ by subtracting the common series starting
at $j$ with every translation equal to $2.5\vx$. Write $Y_j$
for the projection by $H_j$ of this centered tail. Their recursion is
\[
 Y_{j+1}=B_j\big(Y_j-H_j(c_{j,\omega_j}-2.5\vx)\big).
\]
Since $\|B_j^{-1}\|<0.607$, $\|Y_j\|\le
2.500001/(1-0.607)<7$. At any node of length $j\le2n$ the
possible $Y_j$ have diameter at most
$1.649^j10^{-16}\rho^{-n}\le10^{-16}$ by
\eqref{proj} and $1.649^2<\rho$.

Use squares of side $1/64$ on $[-7,7]^2$, with integer indices
in scaled coordinates. For each square $I$ and digit $d$, form
the axis-parallel bounding rectangle of
\begin{equation}\label{planar}
 (-P+iQ)(I-64(d-2.5))
\end{equation}
and pad on every side by $10^{-3}$ in scaled units. Use the
squares in the box meeting its interior. Define $U_0(I)=1$ and
\[
 U_{r+1}(I)=\sum_{d=0}^{5}\max_J U_r(J),
\]
where $J$ ranges over the indicated squares for $I,d$, and an
empty maximum is zero. Choose one representative tail at each
nonempty node. Its square and that of each child satisfy this
transition. The parent's representative can move by $10^{-16}$,
the matrix changes by at most $4\cdot10^{-10}$, and the digit
vector in the quotient changes by less than $3\cdot10^{-8}$.
Their combined effect after scaling is less than $10^{-4}$.
Thus a square on a boundary may be chosen either way. Induction
bounds the number of extensions of length $r$ by $U_r(I)$.

Taking extrema of the two real linear functions in \eqref{planar}
at corners and using integer endpoints after outward rounding gives
\[
 \max_I U_{40}(I)=1405490766787687=:M .
\]
This is the second grid computation in the verification files.
Applying the bound in successive blocks of length $40$ gives at
most $6^{39}M^{n/40}$ continuations. The uniform product measure
restricted to $F$ therefore gives the target mass at most
$6^{39}2^{qn}M^{n/40}6^{-2n}$. Consecutive radii differ by
a constant factor. The mass distribution bound now yields
\[
 \dH K_6\ge
 \frac{\log36-(\log M)/40-q\log2}{\log\rho}>2.70649 .
\]
For the reverse estimate a cylinder of length $n$ is covered
by an ellipsoid with semiaxes a fixed constant times the singular
values of $A_n$. Each singular value is at least $\rho^{-n}$.
Covering in principal axes by cubes of side $\rho^{-n}$ gives
at most $C\rho^{3n}|\det A_n|$ cubes per cylinder. Consequently
\[
 \dH K_6\le 3+\frac{\log(6\cdot0.13534)}{\log\rho}<2.792 .
\]

\section{A covering with controlled digit gaps}\label{sec:cover}

We now construct intersections. The following finite certificate
uses coordinates multiplied by $64$. A cell of index $(i,j,k)$
is the product of the three closed unit intervals with those left
endpoints. A cell can be used at any point of its boundary.
Let $J(I)$ be the axis-parallel bounding box of $\G I$ enlarged
by $10^{-6}$ on every side. For each coordinate interval $[l,h]$
in this box take indices from $\lfloor l\rfloor$ through
$\lceil h\rceil-1$. Call the resulting cells the targets of $I$.

\begin{lemma}\label{cover}
There is a finite family of cells $\HH$ with ranks from $1$ to $7$
containing the cell $(78,-118,133)$. For each target $I'$ of
$I\in\HH$ a digit $d$ can be chosen such that
$I'+64d\vx\in\HH$, with $|d|\le5$. If $|d|=5$ the new rank
is strictly smaller than the old one. The cells have
$-160\le i<160$ and $-400\le j,k<400$.
\end{lemma}

\begin{proof}
Here are the construction and exact finite tests. Begin with all
cells in the stated index box. At each round retain precisely
the current cells whose every target is a translate by $-64d\vx$,
$|d|\le5$, of a current cell. The counts after rounds $1,2,41,42$
are respectively
\[
 89699042,\qquad49190200,\qquad10101838,\qquad10101838.
\]
The last family contains the required initial cell.
Mark the targets reachable by translating any member of this
family by $-64d\vx$, $|d|\le4$. In each batch take all unranked
members whose targets are entirely marked, assign them the current
rank, then mark the translates of the new batch by $\pm320\vx$.
The seven counts in order are
\[
 8407404,\quad1457674,\quad199482,\quad32474,\quad4248,\quad538,\quad18 .
\]
Their sum is the family size. To reproduce the computation the
three intervals before padding are
\[
 \begin{split}
 &[-E(i+1),-Ei],\\
 &[-P(j+1)-Q(k+1),-Pj-Qk],\\
 &[Qj-P(k+1),Q(j+1)-Pk].
 \end{split}
\]
Multiplication by $10^{10}$ makes all endpoints and the padding
integers. The supplied program uses packed binary rows for finding
the family and a separate direct scan for the rank test. The latter
checks $391804746$ target incidences in the admitting batches.
\end{proof}

\subsection*{Independent perturbations of translations}
Fix $d$ and $t$ as in \eqref{cross}. Begin with differences
$1,3,2$, using the prescribed first pair $(d,d-1)$ and fixing
any realizations of the next two differences. A bounded path
in \eqref{states} suffices. We introduce a delay $L=28$ and set
\[
 S_j=R_j-\sum_{i=\max(0,j-L+1)}^j
       G_{j-1}\cdots G_i\epsilon_i ,
\]
where the product is the identity for $i=j$. Thus $S_0=\vx-t$,
and for $j\ge1$
\[
 S_j=G_{j-1}S_{j-1}+d_j\vx+f_j,\qquad
 f_j=\begin{cases}
  0 & j<L,\\
  G_{j-1}\cdots G_{j-L}\epsilon_{j-L}&j\ge L.
 \end{cases}
\]
The bound $64\|f_j\|\le64(2.72)^{28}\,2\sqrt3\,10^{-26}
<10^{-10}$ holds throughout.

For the central matrices and $t=0$ we have
\[
 S_2=(1.23421061\ldots,-1.84121280\ldots,2.08370501\ldots).
\]
In scaled coordinates its distance from the boundary of the
initial cell is greater than $0.0102$. Perturbations of the matrices and the translation
$t$ in \eqref{box} and \eqref{cross} change the scaled position by
less than $0.005$, by the two products in $S_2$.
If $64 S_{j-1}\in I$, then $64(G_{j-1}S_{j-1}+f_j)$ lies
inside the padded box, since the matrix error in each coordinate
is bounded by $960(1.01\cdot10^{-10})$. Choose a target containing
this point and apply Lemma~\ref{cover}. Fix deterministic choices
at each ambiguity. The resulting scaled $S_j$ stays in the family.
All $R_j$ are bounded as well, since the delay is fixed.
Most importantly, a change of the realizing pair at position $m$
cannot affect the selected differences through $m+L-1$.

\subsection*{The opening example}
For the central system take $t=0$ and the first pair $(1,0)$.
The construction extends the initial differences $1,3,2$ to an
infinite path of bounded residuals. Equality of its two outputs
forces the first five differences to be $(1,3,2,1,-5)$ by
\eqref{fiveprefix}. Since $c_{j,d}=d\vx$, the residuals depend
only on the differences. Choose the first five digits as $13210$
and $00005$ and keep the constructed tails. Replacing the pair
$(1,0)$ at position $3$ by $(2,1)$ leaves the differences
unchanged and shifts each output by $\T^3\vx=(r^3,\zeta^3)$.
This proves \eqref{twopoints}. For perturbed translations we use
the delayed construction above, which allows the later differences
to adapt.

\subsection*{Two successive maximal gaps}
Call a position free when $|d_j|\le4$, considering only positions
after the fixed prefix. By the rank rule every seven consecutive
positions contain a free one. If three consecutive free positions
are $m,m+7,m+14$, we claim $|d_{m+7}|\le3$. Indeed the cells
at $m$ and $m+7$ must both have rank seven, since six strict
rank decreases follow each. The rank seven indices consist of
\[
 (94,j,45),\ \ 65\le j\le69,\qquad
 (94,j,46),\ \ 64\le j\le67,
\]
and their reflections $(i,j,k)\mapsto(-1-i,-1-j,-1-k)$.
For every two corresponding centers $u,u'$ and every word
of six digits $\pm5$ followed by one digit $\pm4$, take $u'$
backwards through the seven maps $x\mapsto\G x+64d\vx$.
The minimum sup distance to $u$ over the $18^2\,2^7=41472$
choices exceeds $0.6306$. The test uses the inverse
$(x,z)\mapsto(-x/E,z/(-P+iQ))$ after subtracting $64d\vx$,
rounding each coordinate down to $10^{-22}$ with cumulative
Euclidean error below $10^{-19}$. True end positions in the
two cells would give distance at most
\[
 \tfrac12+\tfrac{\sqrt3}2(0.607)^7+
    10^{-6}\sum_{r=1}^7(0.607)^r<0.53 ,
\]
since every scaled step differs from its nominal image by
less than $10^{-6}$ in Euclidean norm. This proves the claim.

\section{A measure on every translated intersection}

At a free position choose two consecutive realizations of $d_j$,
meaning that the second adds $1$ to both digits of the first.
Use three consecutive realizations when the preceding free position
is exactly seven steps back and $|d_j|\le3$. Always use the lowest
possible digits and give the allowed choices equal probabilities.
An extreme difference has a single realization.
All choices give points in the intersection by \eqref{states}.

In $N$ complete gaps between free positions let $D$ count the
occurrences of two successive gaps of length seven. If $r$ gaps
have length seven, their runs number $r-D\le N-r+1$.
The total length is thus at most $(13N+D+1)/2$. Each double
seven forces a ternary choice at its middle position. Therefore
the negative logarithm of the probability of a prescribed path
through the gaps is at least $N\log2+D\log(3/2)$.
Since $\log(3/2)>(\log2)/13$ and the initial and final incomplete
gaps are bounded, every path prefix of length $n$ has probability
at most
\begin{equation}\label{mass}
 C\exp(-2n(\log2)/13).
\end{equation}

\subsection*{Separation of paths}
Let $m$ be the first differing choice of two paths. The differences
$d_j$ selected by the rule are identical through $m+27$. The
first addresses at $m$ differ by one or two units. At the next
$27$ positions the digits of those addresses differ by at most
one, except at a ternary choice where they can differ by two.
Such a ternary choice is at least seven places after $m$.

Write $\zeta=(-P+iQ)^{-1}$. The vectors $V_i$ from Section~3 give
\[
 \sum_{i\ge1}|\re\zeta^i|<0.908,\qquad
 |\operatorname{Im}\zeta^k|>0.08|\zeta|^k\quad(1\le k\le7).
\]
For the first inequality the sum through $60$ is below $0.9079$
and the remaining tail is at most $0.607^{61}/(1-0.607)$.
The finite strict comparisons are checked on the grid with
rounding errors below $10^{-19}$ in each power.
For the projected tail at $m$, the perturbations in the products
and translations and the term $l_m x$ contribute in total
less than $10^{-5}$, by the product estimate in Section~3 and
$\|l_m\|\le10^{-8}$. Thus the real part of the difference in
this complex quotient has absolute value at least
\[
 1-0.908-\frac{0.607^7+5(0.607)^{28}}{1-0.607}-10^{-5}>0.014.
\]
Applying \eqref{proj} back to the original output gives distance
at least $0.014(1.649)^{-m}$. Together with \eqref{mass} this proves
\eqref{cross} by the mass distribution bound.

Taking $t=0$ gives a chain of intersections of all six first
cylinders at every starting level. At each depth the intersection
graph of cylinders is connected by induction. The children of each
vertex form a connected graph, and a point shared by two parents
belongs to some child of each. The diameters tend uniformly to
zero, so no two disjoint nonempty compact sets can partition
$K_6$. This proves connectedness.

\subsection*{Avoiding analytic zero sets}
Suppose $G_j=G$ is fixed. Make a fixed real change of coordinates
in which $G^{-1}$ acts as $(x,z)\mapsto(a x,b z)$ and $\vx$ has
coordinates $(1,1)$. Here $a$ is real and $b$ nonreal. We record
the numerical slack for this step. The three eigenvalues of $\G$
are more than two apart. On a circle of radius $1/2$ about any
one of them the resolvent norm is at most $2$. The resolvent
identity and integration around the circle show that each
spectral projection changes by less than $10^{-8}$ under
\eqref{box}. The ranks stay one by continuity along the segment.
On each projected line use the original coordinate functional
(real for the real line and $z$ for the chosen complex line),
normalizing its value on the projection of $\vx$ to one.
These coordinates have operator norm below $3$. The spectrum of
$G$ is within $3.03\cdot10^{-10}$ of that of $\G$, by the same
normal resolvent bound. Hence $|a|<0.368$, $0.606<|b|<0.607$,
$|b-\zeta|<10^{-9}$ and
$|\operatorname{Im} b^k|>0.079|b|^k$ for $1\le k\le7$.

The real coordinate is injective on paths: at first difference
its leading digit has magnitude at least one and the normalized
remainder has magnitude at most
\[
 \frac{0.368+0.368^7+5(0.368)^{28}}{1-0.368}+10^{-5}<0.6 .
\]
Its distribution has no atoms by \eqref{mass}.

Let $f$ be real analytic and let $A$ be a positive probability
event of paths on which $f$ vanishes at the output. For almost
every path of $A$, its conditional probability given successive
prefixes tends to one, by martingale convergence. At every
sufficiently long such prefix each permissible continuation of
length $42$ has an extension in $A$, since its relative probability
is at least $3^{-42}$. Take the first two free positions $m,m+k$
after the prefix. They lie in the first $14$ steps and
$1\le k\le7$. Make two separate changes, each by a unit at just
one of these positions, keeping the same choices as the original
path through the following $27$ positions. This is permissible
by the delay, and each modified segment extends into $A$.

For a change at $j$ the difference vector divided by $\pm|b|^j$
has real coordinate tending to zero and complex coordinate within
$0.001$ of $(b/|b|)^j$. Indeed after the leading change the
normalized complex tail is bounded by
$5(0.607)^{28}/(1-0.607)$ plus the translation errors. The two
limiting directions along any convergent subsequence span the
complex plane by the sine bound. Differentiability gives both
planar partial derivatives of $f$ equal to zero almost surely
on $A$. Iterating on events of full relative probability shows
that all planar derivatives vanish there. Analyticity then forces
$f$ to vanish on the entire plane at each such real coordinate.
There are uncountably many such coordinates. Restricting to each
line parallel to the real axis shows $f$ is identically zero.
This proves the final assertion of Theorem~\ref{main}, since
deleting countably many null sets preserves the measure bound
and the algebraic numbers form a countable field.

\section{Verification files}
From the ancillary directory run \texttt{check\_stable.py}.
This program compiles the C++17 listings \texttt{rank.cpp.txt}
and \texttt{plane.cpp.txt} to verify the covering and the planar recursion.
It also checks the original pair count,
the clique size, the two-gap estimate and rational bounds for logarithms.
The programs \texttt{distinct\_blocks.py} and \texttt{check\_union.py}
share the integer difference test and use two counting procedures
to check \eqref{distinct} and the improved dimension estimate.
The reference outputs and commands are listed in \texttt{anc/README.txt}.

The clique count concerns prefixes in one fiber. The measure in
Section~6 counts distinct common values. We make no claim that
one fiber contains infinitely many addresses.

\section*{Contributions and AI assistance}
Rui Hao directed the research on unique addresses and stable intersections in this affine family.

ChatGPT and Codex assisted with the mathematical arguments, literature review, verification programs, integer computations, the count of distinct blocks and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}